\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=25mm,bottom=26mm,footskip=13mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\ifdefined\XeTeXversion
\usepackage[no-math]{fontspec}
\IfFontExistsTF{Palatino}{\setmainfont{Palatino}}{\setmainfont{TeX Gyre Pagella}}
\else
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}

\fi
\usepackage[unicode,hidelinks,bookmarksnumbered]{hyperref}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\DD}{\mathbf D}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\ord}{\operatorname{ord}}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdftitle={Roots of Unity on Curves in Mixed Characteristic: Pole Bounds and Polynomial Translations}}
\newcommand{\alg}{\mathcal A}
\newcommand{\HH}{\mathcal H}
\newcommand{\LL}{\mathcal L}
\newcommand{\PPo}{\mathcal P}
\newcommand{\TT}{\mathbf T}
\newcommand{\ff}{\mathbf f}
\newcommand{\hh}{\widehat{\mathbf f}}
\newcommand{\fr}[1]{\lfloor #1\rfloor}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\pol}{\operatorname{pp}}

\newcommand{\red}{\operatorname{red}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\rk}{\operatorname{rank}}
\makeatletter
\def\ps@licensed{\ps@plain
  \def\@oddfoot{\normalfont\rlap{\footnotesize
    \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}\hfil\thepage\hfil}%
  \let\@evenfoot\@oddfoot}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\intextsep}{9pt plus 2pt minus 2pt}
\thispagestyle{licensed}
\begin{center}
{\LARGE\bfseries Roots of Unity on Curves in Mixed Characteristic\par}
\vspace{5pt}{\Large Pole Bounds and Polynomial Translations\par}
\vspace{10pt}
{\large Chunqing Liu \qquad Chuyu Liu\par}
\end{center}
\begin{abstract}
We study functions on a smooth projective curve over $\Z_p$ with prescribed poles, value one at a base point and $p$th power one. We allow simultaneous multiplicative relations. For fixed disjoint poles the dimension of the $j$th integral layer for one function counts special-fibre sections vanishing at the base point after each pole bound is divided by $p^j$ and rounded down. For arbitrary effective horizontal Cartier divisors we identify the dual of the coordinate ring modulo $p^n$ with polynomials killed by $p\,d$ whose translates satisfy the pole bounds coefficient by coefficient. The comparison is finite and remains valid when sections fail to lift. It recovers the layer algebras, their products and the elementary divisors. The obstruction varies affinely with the last digit of the divisors. On a curve over $\Z_2$ it kills the product of two surviving tangent parameters. We compute the layer for every deformation of this divisor fixed modulo four.
\end{abstract}
\noindent{\small\textbf{Keywords.} Cartier divisors, Frobenius, Witt vectors, elementary divisors, Weierstrass gaps.\par}
\smallskip
\noindent{\small\textbf{2020 Mathematics Subject Classification.} Primary 14H25. Secondary 14H55, 14G17, 14L15, 13C12.\par}

\section{What does a pole bound measure?}\label{sec:main}
Fix a prime $p$, set $R=\Z_p$, $R_n=R/p^n$ for $n\ge1$, and $k=\F_p$. Let $X/R$ be a smooth projective relative curve with geometrically integral fibres and a section $y$. Write $X_n=X_{R_n}$ and $C=X_1$. For $1\le i\le r$ let $D_i$ be effective horizontal Cartier divisors disjoint from $y$. They need not split or be disjoint from each other. Write $\DD=(D_i)_i$ and let $M$ be a finite matrix with $r$ columns and $h$ rows of nonnegative integers. Denote by $B$ the coordinate algebra of the functor on commutative $R$-algebras $S$ defined by
\begin{equation}\label{eq:functor}
 u_i\in H^0(X_S,\OO(D_i)),\qquad
 u_i(y)=1,\qquad u_i^p=1,\qquad
 \prod_i u_i^{e_i}=1\quad(e\in M).
\end{equation}
Here $e$ runs over the rows of $M$. We compare products in the sums of the prescribed divisors, with $1$ the constant rational function. For a single function without extra relations write $B_D$. These equations have a unique geometric solution. Yet their integral algebra can distinguish two choices of poles on the same curve even when their reductions as abstract algebras are isomorphic.

For $j\ge0$ put $q=p^j$. Write $\bar D_i=D_i|_C$, and let $C_j^0$ denote the special-fibre algebra of \eqref{eq:functor} for the bounds $D_i^{[j]}=\fr{\bar D_i/q}$, rounding each multiplicity down. Our objects of comparison are
\begin{equation}\label{eq:objects}
 S_j=B/(pB+B[p^j]),\quad b_j=\dim_k(p^jB/p^{j+1}B),\quad B[p^j]=\ker(p^j:B\to B).
\end{equation}
Multiplication by $p^j$ identifies the vector space of $S_j$ with the indicated layer. We always use the quotient algebra structure on $S_j$. If $j>0$, multiplying inside $B/p^{j+1}B$ instead would make all products in that layer zero.
\begin{theorem}[Fixed poles]\label{thm:count}
Suppose the $D_i$ are sums of members of a common disjoint family of finite \'etale horizontal prime divisors. Put $C_j=C_j^0$. Pullback along the $j$th Frobenius of the source curve induces a canonical isomorphism of augmented $k$-algebras
\begin{equation}\label{eq:algebra}
                      S_j\xrightarrow{\ \sim\ } C_j .
\end{equation}
For one function with no additional relations, put $D_j=\fr{\bar D/p^j}$. Then
\begin{equation}\label{eq:count}
 \dim_k(p^jB_D/p^{j+1}B_D)
    =\# H^0(C,\OO_C(D_j-y))=p^{h^0(C,\OO_C(D_j-y))}.
\end{equation}
\end{theorem}
The count includes zero. The sections being counted need not lift to characteristic zero. In Section~\ref{sec:jump} a single extra section in characteristic three accounts for two cyclic summands of order nine.

For $X=\PP^1_R$, $y=0$ and $D=2\infty$, write $u=1+aT+bT^2$. At $p=2$ the equations are
\begin{equation}\label{eq:small}
 2a=0,\qquad a^2+2b=0,\qquad 2ab=0,\qquad b^2=0.
\end{equation}
They give $4b=0$. In weight two, with $a,b$ of weights one and two, the only relations are $2a^2=0$ and $a^2+2b=0$. Thus $b$ has order four. Formula~\eqref{eq:count} gives layer dimensions $4,2,1,1,\ldots$ and hence the complete torsion group $(\Z/2)^2\oplus\Z/4$.

\subsection{The translation comparison}\label{sec:introtranslate}
For moving divisors, $C_j^0$ still maps onto $S_j$. Its kernel can contain a product while containing neither factor. To detect this kernel we work with linear functionals at precision $p^{j+1}$.

Let $Z$ be the reduced union of the supports of $\bar D_i=D_i|_C$. If $Z$ is empty the answer is $B=R$. Otherwise put $U_n=X_n\setminus Z$, $U=U_1$, and
\begin{equation}\label{eq:V}
 V=\ker(M:k^r\to k^h)\otimes_k H^0(U,\OO(-y)),
 \qquad F(v_i)_i=(v_i^p)_i .
\end{equation}
Choose a $k[F]$-basis $f_\beta=(f_{\beta i})_i$ of $V$ as constructed below. Use one variable $T_\beta$ per basis vector. For each $i$, let $\hh_i=(\widehat f_{\beta i})_\beta$ consist of arbitrary lifts to $U_n$ vanishing at $y$. Such lifts exist since $U$ is affine and $U_n$ is a nilpotent thickening. Each polynomial uses only finitely many variables.
\begin{theorem}[Translation comparison]\label{thm:main}
The algebra $B$ is finite over $R$. For all $n\ge1$ there is a natural $R_n$-linear isomorphism
\begin{equation}\label{eq:translate}
 \Hom_R(B,R_n)\ \simeq\
 \LL_n(\DD):=\left\{P\in R_n[\TT]:
 \begin{array}{l}p\,dP=0,\\
 P(\TT+\hh_i)\in H^0(X_n,\OO(D_i))[\TT]\quad(\forall i)
 \end{array}\right\}.
\end{equation}
Here $d$ differentiates the polynomial variables. The condition on each coefficient uses the actual divisor on $X_n$. The isomorphism is independent of the lifts and equivariant under changes of $k[F]$-basis. It is compatible with isomorphisms of the pointed data and with enlargement of the bounds on a fixed $Z$.
\end{theorem}
In particular the right side is given by linear conditions. No integral presentation of $B$ is needed to form it. A finite bound on the variables and degrees is given in Theorem~\ref{thm:finite}.
\subsection{The layers}\label{sec:layers}
Keep the original $Z,V$ and variables when using smaller bounds, even if their support shrinks. Write $\red_p$ for the image under reduction of polynomial coefficients. Define
\begin{equation}\label{eq:K}
 K_j=\{Q\in k[\TT]\mid Q^{p^j}\in\red_p\LL_{j+1}(\DD)\}.
\end{equation}
\begin{cor}\label{cor:layer}
Under the characteristic-$p$ identification \eqref{eq:translate}, $K_j$ is a subcoalgebra of $(C_j^0)^\vee$. Source Frobenius induces a canonical identification
\begin{equation}\label{eq:layer}
 S_j\simeq C_j^0/K_j^\perp,\qquad
 \dim_k(p^jB/p^{j+1}B)=\dim_k K_j .
\end{equation}
The coproduct on $K_j$ is $Q(\TT+\TT')$. Thus the comparison determines the quotient algebra and all products in the associated graded ring.
\end{cor}
Theorem~\ref{thm:count} is the case $K_j=(C_j^0)^\vee$. In general, Proposition~\ref{prop:connecting} identifies $K_j$ with the kernel of a single map of principal parts. Varying the divisors while fixing them modulo $p^j$ changes this map by an explicitly linear term (Theorem~\ref{thm:variation}). On the curve $w^3=t^{16}+t+1$ at $p=2$ we find
\begin{equation}\label{eq:sample}
       C_2^0=k[a,b]/(a^2,b^2)\ \longrightarrow\ S_2=k[a,b]/(a,b)^2 .
\end{equation}
Both tangent directions survive. A gap at pole order $26$ prevents a section of order $18$ from lifting and kills their product. For all deformations fixed modulo four, just two coefficients of the change in the local equation determine the remaining linear relation (Theorem~\ref{thm:family}).

\subsection{Relation to previous work}\label{sec:prior}
In the affine flag quotient for $\mu_p$, Pappas and Rapoport \cite[\S3.a(c), (3.5)]{PR} give the negative Laurent coordinates in characteristic $p$. Restricting to finitely many negative coefficients gives exactly $j=0$ for one pole on the projective line. Pellikaan's two-variable zeta function \cite[Definition 3.1, Proposition 3.5]{Pel} groups divisor classes by degree and dimension of sections. Formula~\eqref{eq:count} reads a section count for a specified divisor from integral torsion.

The deformation of Sekiguchi, Oort and Suwa \cite[Ch.~I, \S2]{SOS} connects Kummer and Artin--Schreier sequences through a finite flat kernel. For odd $p$ and $\nu\ge1$, over the completed maximal unramified base, the special fibres of Buium's positive finite-order arithmetic jets of $\mu_{p^\nu}$ have free variables \cite[Proposition 5.5(2), (5.3)--(5.5)]{Bui}. In our bounded problem the special fibre is finite and the coordinate algebra may have torsion. A bound is generally lost upon multiplying two solutions. For example, over $k[a,b]/(a^p,b^p)$ the product of $1+aT$ and $1+bT$ need not have degree one.

Several ingredients of the polynomial description are classical. Without bounds, the special-fibre distributions form a restricted enveloping algebra as in \cite[VII$_{\rm A}$, 5.3 and VII$_{\rm B}$, 4.4]{Gab}. The integral coordinates use the last ghost polynomial as in Kato \cite[p.~32]{Kato}. For fixed support, the valuation inequalities agree with those for Witt divisorial sheaves \cite[Definition 3.1 and Remark 3.4]{Tan}. The kernel $W[p]$ occurring in \cite[Construction 4.16, Propositions 4.18 and 4.20]{LM} concerns the homotopy sheaf of a derived quotient. Removing $p^j$-torsion itself is familiar from d\'ecalage \cite[Lemma 6.4]{BMS}. Here the issue is to characterize its surviving dual on the curve. Independent arguments keep track of all polynomial multiples of each equation. A split system of Taylor coefficients recovers them from one translation per label.

In the setting of \cite[Definition 2.5 and Remark 2.6]{Sch}, take split marked legs on $C$, a framed trivial bundle of rank $p$ and a scalar modification $uI_p$ normalized at $y$. Its determinant is one exactly when $u^p=1$. This gives the one-function special fibre with a bound on $u$. The Frobenius in that definition acts on the test scheme. Our Frobenius acts on the source curve and fixes test coefficients. The integral model here is defined directly by \eqref{eq:functor}.

\section{Integral equations and the Frobenius bound}\label{sec:integral}
\subsection{Sections after base change}\label{sec:mom}
A horizontal effective divisor in our setting is relative Cartier. Its equation is a nonzerodivisor on the special fibre, and its structure sheaf is flat over $R$ by the local flatness criterion. It is finite over $R$ by properness and quasi-finiteness. We may therefore compare sections on the complement of the poles after any base change. Also $H^0(X_S,\OO)=S$ by geometric integrality and cohomology and base change. This handles the empty support. Assume henceforth that $Z$ is nonempty.
Take a large effective divisor $H$ away from $y$ dominating all bounds, of degree greater than $\max(0,2g-2)$. Here $g$ is the genus of the fibres. For bounds on $X$ one can take a large multiple of their sum. For integers $a>0$, formation of the finite free module of sections of $\OO(aH)$ commutes with arbitrary base change by fibrewise vanishing and the base change theorem \cite[Tags 0A1G, 0BDM, 0B5B]{Stacks}. Indeed a finite free complex representing cohomology over the local ring reduces after cancellation of unit entries to degree zero, as is seen on the special fibre. Evaluation at $y$ splits by constants. Choose a parameter $t$ along $y$. The jet through degree $a\deg H$ is injective on the special fibre, since a nonzero section cannot vanish to order greater than the degree. A full-rank minor is a unit over $R$, giving a split injection.
Let $\alg_H$ be the polynomial coordinate algebra of $r$ sections with bound $H$ and value one at $y$. In this algebra impose the vanishing of the images of the universal sections in the principal parts
\begin{equation}\label{eq:residual}
 H^0(X,\OO(H)/\OO(D_i))=H^0(H-D_i,\OO(H)|_{H-D_i}).
\end{equation}
The modules on the right are finite free. The defining sequences of sheaves stay exact over arbitrary $S$. Hence the correct space over $S$ is the kernel of the base-changed map from the large space. It need not be obtained by tensoring the original kernel with $S$. Call each product on the left of a multiplicative equation a word. For a word of positive total degree $a$, including $u_i^p$, set its positive Taylor coefficients through $a\deg H$ at $y$ equal to zero. The split jet test proves that these equations impose all coefficients and represent \eqref{eq:functor}. Adding smaller bounds gives a closed immersion by the same construction.
\begin{lemma}\label{lem:finite}
The augmentation ideal $J$ of $B$ at $u_i=1$ is a finite abelian $p$-group under addition. In the one-function case with no extra words,
\begin{equation}\label{eq:trunc}
 B_D/pB_D\simeq k[z_1,\ldots,z_h]/(z_1^p,\ldots,z_h^p),
 \qquad h=\dim_k H^0(C,\OO_C(\bar D-y)).
\end{equation}
\end{lemma}
\begin{proof}
Choose a basis $f_1,\ldots,f_h$ of the indicated space. Write $u=1+\sum z_i f_i$. The functions $f_i^p$ are linearly independent over $k$. Hence $u^p=1$ imposes exactly the stated powers, proving \eqref{eq:trunc}. The joint special fibre is a quotient of the tensor product of the separate algebras and has finite length. After inverting $p$, a Taylor series at $y$ with constant term one and $p$th power one equals one, by comparing successive coefficients. The jet argument gives $B[1/p]=\Q_p$. The finitely many generators of $J$ as an ideal are therefore killed by a common power of $p$. Since $J/pJ$ is finite, its successive quotients under multiplication by $p$ are finite too. Finally $B=R\oplus J$ as an $R$-module.
\end{proof}

\subsection{Descent on the source}\label{sec:forced}
Pullback along $F_C^j$ sends $\sum a_\ell f_\ell$ to $\sum a_\ell f_\ell^q$, leaving the test coefficients $a_\ell$ unchanged. The linear embedding on spaces of sections is a closed immersion on the associated affine spaces. Pullback preserves and reflects all product equations since the injection $k(C)\to k(C)$ remains injective after tensoring over $k$. This gives a surjection $\rho_j:B/pB\to C_j^0$.
\begin{lemma}\label{lem:upper}
The quotient map $B/pB\to S_j$ factors through $\rho_j$.
\end{lemma}
\begin{proof}
In the Taylor expansion $u_i=1+\sum_{\ell>0}a_{i\ell}t^\ell$ at $y$, differentiation of $u_i^p=1$ and multiplication by $u_i$ give $p u'_i=0$. Thus
\begin{equation}\label{eq:derivative}
        p\ell\,a_{i\ell}=0,\qquad q\nmid\ell\ \Longrightarrow\ a_{i\ell}\in B[p^j].
\end{equation}
Only powers of $t^q$ survive in $S_j$. Put $K=k(C)$. In the completed field at $y$ we have
\begin{equation}\label{eq:intersection}
                     K\cap k((t^q))=K^q.
\end{equation}
To see this, take a rational uniformizer $t$ on $C$. A change of parameter preserves the subfield of $q$th powers. The degree $[K:K^p]$ is $p$ by the function-field degree of Frobenius \cite[Tag 0CCV]{Stacks}. Since $t$ has valuation one, $1,t,\ldots,t^{p-1}$ form a basis over $K^p$. Comparing exponents modulo $p$ in the completion proves \eqref{eq:intersection} for $j=1$, and iteration gives the assertion.

Poles of $q$th powers have their orders multiplied by $q$. Thus on $H^0(C,\OO_C(\bar D_i))$ the missing Taylor coefficients cut out exactly the pullback of $H^0(C,\OO_C(D_i^{[j]}))$. A finite subset of these linear equations suffices in this finite-dimensional space. Their kernel commutes with tensoring by $S_j$ over $k$. Each universal function over $S_j$ therefore descends uniquely. The descended functions have value one at $y$ and satisfy all the multiplicative equations, since the pullback $K\to K$ remains injective after tensoring over $k$. This gives the factorization.
\end{proof}
The same lemma applies at precision $n\ge j+1$ to the reduction of an integral model. Indeed $S_j$ is the image of multiplication by $p^j$ modulo $p^{j+1}$ as a vector space, and its quotient ideal is the kernel of that operation on $B/pB$. We make no assertion that $S_j$ commutes with arbitrary change of base. For example $B=\Z_2[a]/(2a,a^2)$ for one simple pole on the line. Here $S_1(B)=k$, whereas $S_1(B/2B)=0$.

\section{Distributions on the punctured curve}\label{sec:polys}
\subsection{A common space of moments}\label{sec:dist}
On $X_n$ one may use large multiples of fixed disjoint finite \'etale lifts of $Z$. These lifts exist by smooth lifting over unramified extensions. The resulting finite maps into $X$ are closed immersions by reduction and Nakayama, and their images are Cartier by \'etale local splitting. If $\bar E\ge\bar D_i$ then $nE\ge D_i$ on $X_n$, since local equations satisfy $e\in(d_i,p)$ and hence $e^n\in(d_i,p^n)$. The residual equation is regular on the special fibre, so the difference is relative Cartier. This also shows cofinality for these large bounds on $X_n$.

A distribution at precision $n$ means an $R_n$-linear functional on a solution algebra with some finite pole bounds on $X_n$ supported over $Z$. We identify it with its pushforward to larger bounds. These maps are injective because a smaller bound gives a closed immersion by the principal-part construction. Let $\mathcal D_n$ be the resulting union. A distribution is supported at $\DD$ if it factors through the solution algebra with those bounds. For a list $I=(i_1,\ldots,i_d)$ of labels define its moment on the product of $d$ copies of $U_n$ over $R_n$ by
\begin{equation}\label{eq:mom}
  m_I(L)=(L\otimes1)\left(\prod_{\nu=1}^d u_{i_\nu}(P_\nu)\right),
     \qquad m_\varnothing(L)=L(1).
\end{equation}
The $P_\nu$ are independent arguments. These moments separate distributions. Indeed the linear coordinates of the ambient normalized sections are combinations of Taylor coefficients at $y$ by split injectivity. Taking coefficients in different arguments of a moment recovers the value on every monomial in those coordinates.
\begin{lemma}\label{lem:slots}
A distribution is supported at $\DD$ if and only if the moment for each nonempty list extends in the first argument with bound $D_{i_1}$ on $X_n\times U_n^{d-1}$.
\end{lemma}
\begin{proof}
In the forward direction apply the functional on the coefficient factor of the product of universal sections, locally in the indicated invertible sheaf. In the reverse direction take a common large free bound. Extract arbitrary Taylor coefficients at $y$ in the last $d-1$ slots. Each resulting section in the first slot has the required bound. By linearity the functional therefore kills each forbidden principal-part coefficient multiplied by any ambient coordinate monomial. These multiples span the entire ideal imposing the bounds. This proves the assertion without a tensor product formula for small spaces of sections.
\end{proof}
\subsection{Coordinates and precision}\label{sec:coord}
Write $s=\dim_k\ker(M\bmod p)$ and select $s$ of the original labels so that projection identifies this kernel with $k^s$. Put $W_m=H^0(C,\OO_C(mZ-y))$. The maximum pole order gives the filtration $V_m=W_m^s$, with $V_0=0$. It satisfies
\begin{equation}\label{eq:fil}
                   F V\cap V_m=F V_{\fr{m/p}} .
\end{equation}
Choose a basis of $V/FV$ adapted to the induced filtration and representatives $f_\beta$ of the same orders. Reducing modulo $FV$ and using \eqref{eq:fil} inductively shows that $F^a f_\beta$ form a $k$-basis of $V$ adapted to the filtration. Independence follows by reducing a relation modulo $FV$ and then cancelling $F$. We may and do make the choices separately in the $s$ selected coordinates. Give $T_\beta$ weight $m_\beta$, the maximum pole order of $f_\beta$.

Write $\HH_n=\{P\in R_n[\TT]:p\,dP=0\}$. For a monomial $c_\alpha\TT^\alpha$ this condition means $p\alpha_\beta c_\alpha=0$ for every $\beta$. In particular $\bar P$ is a unique $p^{n-1}$-st power. Subtract that power of any lift of its root and divide the coefficients by $p$ in $R_{n-1}$. The result lies in $\HH_{n-1}$. This gives the unique expansion with digits $Q_a\in k[\TT]$
\begin{equation}\label{eq:ghost}
  P=\sum_{a=0}^{n-1}p^a\widetilde Q_a^{\,q_a},
           \qquad q_a=p^{n-1-a}.
\end{equation}
Conversely the derivative of each summand satisfies the condition. The tilde denotes arbitrary lifts. If $x\equiv x'\bmod p$, then $x^{p^b}\equiv (x')^{p^b}\bmod p^{b+1}$ by the binomial theorem. Thus \eqref{eq:ghost} is independent of the lifts. It identifies the ordinary $p$-typical Witt ring $W_n(k[\TT])$ with $\HH_n$ by the last ghost polynomial, using its integral addition and multiplication laws. In particular in any $R_n$-algebra
\begin{equation}\label{eq:period}
                     P(\TT+p\mathbf A)=P(\TT) \qquad (P\in\HH_n).
\end{equation}
Conversely the coefficients of the independent variables $A_\beta$ of degree one in \eqref{eq:period} give $p\,dP=0$. The same equivalence holds for polynomials with coefficients in any $R_n$-module. Indeed $p^b\binom{a}{b}$ is a multiple of $pa$ in $\Z_p$ for $1\le b\le a$, by $b-v_p(b)\ge1$. Expanding one variable at a time proves sufficiency in this generality.
In characteristic $p$ the intrinsic description of $k[\TT]$ is $\Sym_k(V)/(v^p-Fv:v\in V)$, via $F^a f_\beta\mapsto T_\beta^{p^a}$. A change of basis is an invertible additive polynomial substitution modulo $p$. Lifting the substitution in either direction gives inverse isomorphisms on $\HH_n$ by \eqref{eq:period}. Their compatibility with translation follows from additivity modulo $p$. Thus the test in \eqref{eq:translate} is independent of the coordinates in this sense.

For $n=1$ we have $\HH_1=k[\TT]$. For $n\ge2$ the description of $\HH_n$ alone also follows from \cite[Theorems 1 and 2]{SV} with $m=n-1$ in their notation. In finitely many variables use the flat algebra with commuting $T_i$, commuting $Y_i$ and $[Y_i,T_j]=p\delta_{ij}$. Ordered monomials form a free basis by successive differential Ore extensions. Modulo $p$ the bracket obtained by dividing the commutator by $p$ is the standard symplectic bracket. The intersection of the centre with $R_n[\TT]$ is $\HH_n$. At $p=2$ the correction in \cite[(3.2)]{SV} vanishes on $k[\TT]$ for the primitive $\sum Y_i\,dT_i$, since the Hamiltonian derivations and their squares kill every $T_i$. Reduction and subtraction of successive powers keep the Witt coordinates in $k[\TT]$. None of these ambient identifications imposes pole bounds.

\subsection{From polynomials to distributions}\label{sec:proof}
For $P\in\HH_n$ prescribe the moments
\begin{equation}\label{eq:sum}
        m_I(L_P)=P\left(\sum_{\nu=1}^d\hh_{i_\nu}(P_\nu)\right).
\end{equation}
\begin{lemma}\label{lem:exist}
These prescriptions define an injective linear map $\HH_n\to\mathcal D_n$.
\end{lemma}
\begin{proof}
Choose a common large bound $H$ so that, in each slot, all products of the finitely many lifted functions used in $P$ through its degree lie in $H^0(X_n,\OO(H))$. Such a bound exists by clearing denominators on the punctured curve. Expanding \eqref{eq:sum} gives a tensor of these free section spaces. In a basis $1,h_1,\ldots,h_b$ with $h_a(y)=0$, take the coefficient of $h_{a_1}\otimes\cdots\otimes h_{a_d}$ as the value on the monomial of the corresponding normalized coordinates in slots $i_1,\ldots,i_d$. Permutation of slots preserves the prescription. Inserting $y$ removes a slot, so the constant coefficients agree as well. This gives a functional on the ambient polynomial algebra with exactly the stated moments.

Insert one word at a common point in the moment, keeping all other arguments independent. The change in the argument of $P$ is $\sum e_i\hh_i$, zero modulo $p$ by \eqref{eq:V}. This includes $p$ repetitions of a single label. Equation \eqref{eq:period} leaves the moment unchanged. Extracting coefficients in the other slots proves vanishing on every word equation with every monomial multiplier. Hence the functional is a distribution.

To check separation on polynomials modulo $p$, regard a tuple as a function on the disjoint union of $r$ copies of $U$. The functions $f_\beta^{p^a}$ on this union are linearly independent. Expand the exponents of a monomial in base $p$, writing it as a product of $T_\beta^{p^a}$ with multiplicities less than $p$. Let $d$ be the largest number of factors in a term of a nonzero polynomial. Take the alternating sum of evaluations on all subsets of $d$ slots, with the sign of a subset $J$ equal to $(-1)^{d-|J|}$. Every surviving assignment uses every slot. Thus exactly the terms with $d$ factors remain, each giving the sum of its distinct tensor arrangements times the product of its multiplicity factorials. The latter are units, and distinct terms have disjoint tensor supports. The constant case uses the empty list. Therefore the evaluations separate. Over $R_n$ divide a proposed nonzero relation by its common coefficient power of $p$ and reduce, using flatness of the products of opens.
\end{proof}
\subsection{Recovering a polynomial from its moments}
\begin{lemma}\label{lem:PBW}
Over $k$ every distribution is $L_P$. If its selected $s$ functions have pole bound $mZ$, its polynomial, in the adapted basis, has weight at most $(p-1)s\,m\dim W_m$.
\end{lemma}
\begin{proof}
The classes of the selected coordinate vectors form a basis of $k^r/\operatorname{row}(M)$. Without pole bounds, the corresponding functions can be chosen independently, and all other functions are prescribed products of them. This is valid on every test algebra since the chosen units $u_i$ have exponent dividing $p$. The given distribution is therefore determined by its moments on the selected labels. For the stated bound it gives a functional on the independent problem with this common bound by restriction of coordinates. All other moments follow by repetition at equal arguments.

The independent coordinate algebra has a basis of monomials with all exponents less than $p$ in the coordinates dual to the basis elements $F^a f_\beta$ in $V_m$ from \eqref{eq:fil}. Give these coordinates weight $p^a m_\beta$. Consider a dual monomial of total degree $d$ and weight $w$. Form the product of the corresponding $T_\beta^{p^a}$ and divide by the product of the multiplicity factorials. By \eqref{eq:sum} its distribution has the prescribed degree-$d$ part and vanishes on higher degrees. To see the lower terms, expand a product of $d$ sums over slots, now extracting only positive coordinates. Every occupied slot receives the product of the functions assigned to it. This product vanishes at $y$ and its pole order is bounded by the sum of the assigned weights. Expanding in the adapted basis shows that all lower dual monomials have weight at most $w$.

For this comparison one can place both functionals in the independent problem with bound $\max(m,w)Z$. All coordinates of the smaller space extend by using the same adapted basis. Induction on $d$, subtracting the lower terms within the weight bound, now represents each dual monomial by a polynomial of weight at most $w$. This induction is simultaneous over all finite supports. New coordinates of order above $m$ are allowed in the lower terms, always within the weight $w$. The largest initial degree is at most $(p-1)s\dim W_m$, and each initial coordinate weighs at most $m$. This proves the bound and the assertion.
\end{proof}
\begin{lemma}\label{lem:unbounded}
The map in Lemma~\ref{lem:exist} is surjective for every $n$. Reducing distribution values from $R_n$ to $k$ corresponds to reducing $P$ to $\bar P=Q_0^{p^{n-1}}$.
\end{lemma}
\begin{proof}
Start with Lemma~\ref{lem:PBW}. For $n>1$ represent $L$ at a sufficiently large common bound $H$ lifted from $X$, as allowed by Section~\ref{sec:dist}. Its value reduction kills the image of $B_H[p^{n-1}]$ because every element of $R_n$ killed by $p^{n-1}$ is in $pR_n$. Here $B_H$ denotes the joint algebra at that common bound. By Lemma~\ref{lem:upper} this reduction factors through the special problem of bound $\fr{\bar H/q}$ for $q=p^{n-1}$.
It follows that the reduction of $L$ is the source Frobenius pushforward of a special-fibre distribution. Write the latter as $L_Q$ by Lemma~\ref{lem:PBW}. Its pushforward is $L_{Q^q}$ by \eqref{eq:sum}. Subtract $L_{\widetilde Q^q}$ from $L$ at a common large bound. All values are divisible by $p$. Division of values now gives an $R_{n-1}$-valued functional on the reduction of that same algebra, without any freeness assumption. Apply induction and multiply the resulting polynomial by $p$. This gives the desired polynomial for $L$.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $P(\TT+\hh_i)$ has the required coefficient bounds, substitute the sum over all remaining slots for $\TT$. Lemma~\ref{lem:slots} proves that $L_P$ has the required support. Conversely take the finite monomial span in $\TT$ occurring in this translate. The evaluations on sums over lists of remaining slots separate this span modulo $p$ by Lemma~\ref{lem:exist}. Taking all Taylor coefficients at tuples of $y$ still separates it, since $U^d$ is integral and completion is injective on the local ring. Include the empty list. Finitely many rows already give a square invertible minor modulo $p$. Lifting the rows gives a split injection over $R_n$. If $L_P$ is supported at $\DD$, each row applied to the translate lies in $H^0(X_n,\OO(D_i))$ by Lemma~\ref{lem:slots}. The left inverse recovers every coefficient in that same module. This proves \eqref{eq:translate}. The moment formula commutes with transport of the pointed data. On enlarging the bounds the same moments describe the pushed-forward functional, which gives the stated naturality.
\end{proof}
Equivalently, for the Hasse derivatives $\partial^{[\alpha]}P(\TT)=[\mathbf S^\alpha]P(\TT+\mathbf S)$, the condition is that each $(\partial^{[\alpha]}P)(\hh_i)$ satisfy its bound. Iterativity shows that $\LL_n$ is the largest submodule of $\HH_n$ stable under these derivatives inside the space testing only $P(\hh_i)$. Indeed compositions of Hasse derivatives are binomial multiples of Hasse derivatives. This is the usual translation action \cite[Definitions 2.3--2.4, Theorem 2.7]{DDL}. The split recovery of the coefficients above is what relates that action to the original equations.

\section{The layer algebra and its obstruction}\label{sec:finite}
\subsection{Reduction of values and multiplication}
\begin{proof}[Proof of Corollary~\ref{cor:layer}]
For a finite $R$-module the image of value reduction from its $R_{j+1}$-dual to its $k$-dual modulo $p$ consists precisely of the forms killing its $p^j$-torsion. This follows on free and cyclic summands. Here the image is $K_j^{p^j}$ by \eqref{eq:sum} and \eqref{eq:ghost}. Reducing the translated bound shows that the root lies in $\LL_1(\DD^{[j]})$, since pole orders multiply by $p^j$. In the dual of $B/pB$, the image of $(C_j^0)^\vee$ under $\rho_j^\vee$ is the space of $p^j$-th powers of its representing polynomials. Indeed source Frobenius raises the functions in the moments to $p^j$-th powers and fixes all test coefficients. This pullback is a closed immersion by the linear description in Section~\ref{sec:forced}. Thus the dual of $S_j$ inside $(C_j^0)^\vee$ is exactly $K_j$, and the algebra surjection of Lemma~\ref{lem:upper} has kernel $K_j^\perp$. This gives \eqref{eq:layer}, since $b\mapsto p^jb\bmod p^{j+1}B$ has kernel $pB+B[p^j]$.

Over $k$, splitting a list in \eqref{eq:sum} into two lists identifies the coproduct dual to multiplication with $Q(\TT+\TT')$, by separation in each set of variables. The $p^j$-power map is injective and commutes with this coproduct. This proves the coalgebra assertion. In particular $K_j^\perp$ is an ideal.
\end{proof}
For $a\le b$, write $\rho_{a,b}:S_a\to S_b$ for the quotient map. In root coordinates its dual is $Q\mapsto Q^{p^{b-a}}$, since the two duals embed into $(B/pB)^\vee$ by the indicated powers. In degrees $a,b$ the multiplication of $\operatorname{gr}_p B$ is
\begin{equation}\label{eq:graded}
       (v,w)\longmapsto\rho_{a,a+b}(v)\rho_{b,a+b}(w)\ \in S_{a+b}.
\end{equation}
Indeed, multiply lifts in $B$ scaled by $p^a,p^b$. Each cyclic summand of $J$ of length $e$ contributes one dimension precisely in degrees $0\le j<e$. Writing $m_e$ for the multiplicity of $R/p^e$ gives
\begin{equation}\label{eq:smith}
 \sum_{e>j}m_e=b_j-1,\qquad m_{j+1}=b_j-b_{j+1},\qquad
 \log_p|J|=\sum_{j\ge0}(b_j-1).
\end{equation}
These sums are finite since $b_j=1$ once all smaller bounds are zero. The coalgebra assertion is over $k$. Already over $\Z/4$, $T^2\in\HH_2$ but the coefficient of $TS$ in $(T+S)^2$ is $2$. It is zero for every polynomial in the image of $\HH_2\otimes\HH_2$. We do not use an integral Hopf subalgebra assertion.
\subsection{A single connecting map}\label{sec:connecting}
For the open immersion $\iota_n:U_n\to X_n$, put
\begin{equation}\label{eq:principal}
 \PPo_{i,n}=\Gamma(X_n,\iota_{n*}\OO_{U_n}/\OO_{X_n}(D_i)),\qquad
 e_n(P)=\bigl(\pol_{D_i}P(\TT+\hh_i)\bigr)_i .
\end{equation}
The principal part is taken coefficientwise. Use as target $\mathcal E_n$ the direct sum of polynomials with coefficients in $\PPo_{i,n}$ killed by $p\,d$. The use of the sheaf quotient matters. For example a collection of principal parts need not come from one global function. Each $\PPo_{i,n}$ is a union of free modules from the finite residual divisors in Section~\ref{sec:mom}, with free successive quotients. At adjacent precisions these modules are compatible by base change. In particular a principal part zero modulo $p$ has a unique preimage under the injection from precision $n-1$ given by multiplication by $p$. This also holds in $\mathcal E_n$, since after this division $p\,d$ still vanishes at the lower precision.
Put $\DD^{[j]}=(D_i^{[j]})_i$. For $j\ge1$, $q=p^j$ and $Q\in\LL_1(\DD^{[j]})$, define
\begin{equation}\label{eq:obstruction}
 \partial_j(Q)=\left[\frac{e_{j+1}(\widetilde Q^{\,q})}{p}\right]
       \in(\mathcal E_j/e_j(\HH_j))[p].
\end{equation}
\begin{prop}\label{prop:connecting}
The map $\partial_j$ is canonical and $k$-linear. Its kernel is $K_j$, and the exact loss from the full floor bound is
\begin{equation}\label{eq:rank}
         \dim_k C_j^0-\dim_k(p^jB/p^{j+1}B)=\rk_k\partial_j .
\end{equation}
\end{prop}
\begin{proof}
Reduction of the numerator vanishes by the bound on $Q$. Two polynomials of $\HH_{j+1}$ lifting $Q^q$ differ by $p$ times a unique element of $\HH_j$ in the sense of coefficient injection. Thus any lift in that space gives the same class, which proves additivity. To see that $p$ kills the class, use $p\widetilde Q^{\,q}$ as a lift of zero and compare with the zero lift. The class vanishes precisely when a lower-precision correction cancels all the principal parts, as required by \eqref{eq:K}. The substitution argument following \eqref{eq:period} applies also to $\mathcal E_j$ since the same coefficient congruences hold for module-valued polynomials. This proves invariance. Finally apply Corollary~\ref{cor:layer}.
\end{proof}
We set $\partial_0=0$. Thus the layer algebra in all degrees is $C_j^0/(\ker\partial_j)^\perp$. Even if some principal parts can be corrected separately, the denominator $e_j(\HH_j)$ in \eqref{eq:obstruction} requires one correction working for every coefficient and every label.
\subsection{How many variables are needed?}\label{sec:howmany}
Write $d_{iz}=\ord_z\bar D_i$ and $\ell=n\max_{i,z}d_{iz}$.
\begin{theorem}\label{thm:finite}
For the adapted basis of Section~\ref{sec:coord}, every $P$ in \eqref{eq:translate} has weighted degree at most
\begin{equation}\label{eq:weight}
                     N=(p-1)s\,\ell\,\dim_k W_\ell .
\end{equation}
More precisely its coordinates in \eqref{eq:ghost} satisfy
\begin{equation}\label{eq:digits}
           Q_a\in\LL_1\!\left(\left(\fr{(a+1)\bar D_i/q_a}\right)_i\right).
\end{equation}
If all $D_i$ use a common disjoint family of finite \'etale horizontal primes, one can replace $a+1$ by $1$ in \eqref{eq:digits}, and these sharper conditions are also sufficient.
\end{theorem}
\begin{proof}
Fix $i,z$ and put $d=d_{iz}$. In $\widehat{\OO}_{X,z}\simeq W(k(z))[[t]]$, with $W(k(z))$ the unramified coefficient ring, write a local equation as $t^d+p b$ after multiplication by a unit. Modulo $p^{a+1}$ its reciprocal has a finite geometric expansion with pole order at most $(a+1)d$ in $t$. The translated polynomial therefore obeys that bound coefficientwise at this precision. In its ghost expression the $c$-th lifted polynomial reduces to $Q_c(\TT+\ff_i)$, where $\ff_i=(f_{\beta i})_\beta$. Locally we may replace each lift by one with the pole order of its reduction (zero for a zero coefficient), by \eqref{eq:ghost}.

Induct on $a$. After subtracting the earlier summands, each bounded by $(c+1)d$ for $c<a$, the remaining term modulo $p^{a+1}$ is $p^a$ times a lift of $Q_a(\TT+\ff_i)^{q_a}$. Its reduction after division has pole order at most $(a+1)d$. This uses the flat local coefficient ring. The $q_a$-power multiplies each pole order by $q_a$, proving \eqref{eq:digits}. For fixed disjoint supports use the actual parameter equation $t^d$ at every precision. The same argument gives $d$ in place of $(a+1)d$, and conversely the individual local lifts then satisfy the exact bound term by term.

Let $m_a=\max_{i,z}\fr{(a+1)d_{iz}/q_a}$. By Lemma~\ref{lem:PBW} the weight of $Q_a$ is at most $(p-1)s m_a\dim W_{m_a}$. Lift its coefficients without introducing further monomials. Since $q_a m_a\le\ell$, every summand in \eqref{eq:ghost} satisfies \eqref{eq:weight}.
\end{proof}
There are only finitely many monomials up to weight $N$, since $V_m$ is finite dimensional and all weights are positive. Use their coefficients as unknowns in $R_n$. The derivative equations are diagonal. To test the translations, take a common large bound containing the finitely many coefficient functions and all $D_i$, then apply the finite free principal-part maps of Section~\ref{sec:mom}. This is a finite linear system over $R_n$. Reducing its solution module modulo $p$ inside the polynomial space and taking unique $p^{n-1}$-st roots gives $K_{n-1}$. Reducing the equations first can enlarge the answer.

Under \eqref{eq:ghost}, reduction of functional values by one digit corresponds to Witt Frobenius $(Q_0^p,\ldots,Q_{n-2}^p)$. Injection by multiplication of values by $p$ corresponds to Verschiebung. In general the ordinary truncation of Witt coordinates does not describe reduction. At a fixed bound the comparison is a module comparison. Multiplying tuples adds their pole bounds and defines convolution on distributions. Its moments are products of moments, so $L_P*L_Q=L_{PQ}$ at the sum of the bounds.

\section{Fixed poles and the cyclic tensor lift}\label{sec:norm}
\begin{proof}[Proof of Theorem~\ref{thm:count}]
For $n=j+1$ choose any $Q\in(C_j^0)^\vee=\LL_1(\DD^{[j]})$, where $\DD^{[j]}=(D_i^{[j]})_i$. In the fixed-support part of Theorem~\ref{thm:finite}, the digits $(Q,0,\ldots,0)$ satisfy every bound. Thus $\widetilde Q^{p^j}$ belongs to $\LL_{j+1}(\DD)$, giving $K_j=(C_j^0)^\vee$. Apply \eqref{eq:layer} and, for one function, \eqref{eq:trunc} at the smaller bound.
\end{proof}
\begin{remark}\label{rem:functions}
The cardinality on the right of \eqref{eq:count} has an algebraic interpretation. Put $W=H^0(C,\OO_C(D_j-y))$. Filter the algebra of all functions $W\to k$ by polynomial degree. In coordinates its presentation is $k[z_1,\ldots,z_h]/(z_i^p-z_i)_i$. Indeed the reduced monomials with every exponent less than $p$ form a basis by interpolation. Reduction never increases degree. The associated graded algebra is therefore \eqref{eq:trunc} for $D_j$. This identification is natural for linear maps, since it sends a linear form to its degree-one symbol. Consequently the quotient in \eqref{eq:algebra} remembers the polynomial filtration through its associated graded algebra even when the corresponding sections fail to lift.
\end{remark}
\subsection{The first Witt coordinate as a tensor power}
We now identify the lift just used directly on the defining equations. This explains why one can lift a functional even when no basis of the smaller space lifts. The two ingredients are the symmetric tensor interpretation of polynomial laws \cite[(1.2.13)]{Rydh} and the valuation of short cyclic orbits, related to \cite[Lemma 2.2]{Kal}. We include the argument for arbitrary ideal multiples.
Write $D_i=\sum_\nu d_{i\nu}x_\nu$ on a common disjoint family of finite \'etale primes. Put $\DD_j=(\sum_\nu\fr{d_{i\nu}/q}x_\nu)_i$ on $X$ and choose $E$ on these primes dominating all $D_i$ of degree above $\max(0,2g-2)$.
Use $\alg_E$ for the smaller problem with bounds $\DD_j$ and $\alg_{qE}$ for the larger problem with bounds $\DD$. Denote the defining ideals in these polynomial rings by $I_s$ and $I_b$, respectively. Then $C_j=\alg_E/(p,I_s)$ and $B=\alg_{qE}/I_b$. Componentwise multiplication of $q$ independent tuples of normalized functions gives an integral homomorphism
\begin{equation}\label{eq:delta}
 \Delta:\alg_{qE}\longrightarrow\alg_E^{\otimes q}.
\end{equation}
Its image is invariant under cyclic rotation of the factors. Choose any $k$-linear functional $\lambda:C_j\to k$. Lift its composite on $\alg_E$ to an $R$-linear functional $l:\alg_E\to R$ by choosing lifts of the values on monomials. In particular $l(I_s)\subset pR$. Set
\begin{equation}\label{eq:functional}
                       L=l^{\otimes q}\circ\Delta .
\end{equation}
\begin{lemma}\label{lem:transfer}
For every $f\in\alg_{qE}$ we have
\begin{equation}\label{eq:transfer}
 L(I_b)\subset p^{j+1}R,\qquad L(f)\bmod p=\lambda(\rho_j(\bar f)),
\end{equation}
where $\bar f$ is the image in $B/pB$.
\end{lemma}
\begin{proof}
Take a generating equation $g$ of $I_b$ and an arbitrary multiplier $f$. There are two cases.

For a positive Taylor coefficient of a word at $y$, the word on the product is the product of the words. A term of $\Delta(g)$ is indexed by $q$ nonnegative exponents of positive sum. At least one coefficient in that term belongs to $I_s$. This includes $u_i^p=1$.

At a nonsplit prime we perform the Laurent computation after a finite unramified extension splitting all the primes. Extend $l$ by scalars as well. The old equations generate the base-changed ideal, since the free modules \eqref{eq:residual} split into precisely these coefficient modules. The valuation bound then descends by faithful flatness.
For a forbidden Laurent coefficient at a pole of bound $d$, the exponents have sum less than $-d$. At least one is less than $-\fr{d/q}$. Again at least one factor belongs to $I_s$. The exponents have a common lower bound, so the sum is finite.

Group these exponent tuples into cyclic orbits. If the stabilizer has order $p^t$, the tuple repeats a shorter tuple $p^t$ times. Hence at least $p^t$ factors belong to $I_s$. Multiplying by $\Delta(f)$ preserves membership in $I_s$ in all these positions, term by term. Applying $l^{\otimes q}$ contributes a factor $p^{p^t}$. All tuples in the orbit give the same value since $\Delta(f)$ and $l^{\otimes q}$ are invariant. The orbit contributes a further factor $p^{j-t}$. The total valuation is at least
\begin{equation}\label{eq:orbit}
                          j-t+p^t\ \ge\ j+1.
\end{equation}
This proves the first assertion for the entire ideal.

For the second, take $f$ to be a monomial and keep its occurrences of coordinate functions ordered, even when they repeat. In a basis $1,h_1,\dots,h_b$ of $H^0(X,\OO(E))$ with $h_a(y)=0$, expand each occurrence by multiplying the $q$ universal sections. Each choice records one basis element per slot per occurrence. The coefficient is unchanged by rotation, since products of basis sections commute. Modulo $p$ only fixed choices survive. In each occurrence the same basis element $h$ was used in all slots, giving $h^q$ in $H^0(C,\OO_C(qE))$. The coordinate monomial $v$ in a slot is the same in all slots, and $l(v)^q\equiv l(v)\pmod p$. These are precisely the terms of $\lambda(\rho_j(\bar f))$. Linearity finishes the proof.
\end{proof}
\begin{prop}\label{prop:match}
If $\lambda$ corresponds to $Q$ in characteristic $p$, the functional $L$ modulo $p^{j+1}$ is exactly $L_{\widetilde Q^q}$. In particular it is independent of the monomial lifts defining $l$.
\end{prop}
\begin{proof}
Compute a moment with independent arguments using the ambient sections. The $q$ tensor factors in \eqref{eq:functional} give $q$ copies of the same moment of $l$. On the corresponding power of $U_{j+1}$ its reduction is $Q(\sum_\nu\ff_{i_\nu}(P_\nu))$. Hence
\begin{equation}\label{eq:momentmatch}
 m_I(L)=m_I(l)^q
       =\widetilde Q\left(\sum_\nu\hh_{i_\nu}(P_\nu)\right)^q\pmod {p^{j+1}},
\end{equation}
by the binomial congruence. Now apply separation of moments. Independently of the polynomial calculation, \eqref{eq:transfer} gives $p^jL(f)\in p^{j+1}R$ whenever $p^jf\in I_b$. It follows that every $\lambda$ kills the image of $B[p^j]$ in $C_j$, proving the reverse factorization to Lemma~\ref{lem:upper}.
\end{proof}
For arbitrary moving bounds one can first use fixed disjoint lifts of the special supports. Proposition~\ref{prop:match} places the resulting functional in $\mathcal D_{j+1}$ independently of those lifts, since its moments have the displayed form. Now apply the actual moving principal parts. Equation~\eqref{eq:obstruction} measures exactly whether this cyclic lift can be corrected by $p$ times a lower-precision distribution to have the required support.

\section{What fixed poles detect}\label{sec:minimum}
In this section we restrict the poles to a fixed disjoint set of rational sections and identify these sections with their reductions in the notation for smaller bounds.
\subsection{Weierstrass gaps}
For one function without extra relations and $D=mx$, let $H_x$ be the set of positive integers occurring as the exact pole order of a rational function over $k$ regular away from $x$. Put $N_x(t)=\#(H_x\cap[1,t])$. For $m\ge1$, since $h^0$ jumps by at most one at a rational point, \eqref{eq:count} gives
\begin{equation}\label{eq:orders}
 b_j(mx)=p^{N_x(\fr{m/p^j})},\qquad
 \frac{b_j(mx)}{b_j((m-1)x)}
 =\begin{cases}p& m\in p^jH_x,\\ 1&\text{otherwise}.\end{cases}
\end{equation}
Thus any one fixed positive layer, followed as the bound varies, recovers the entire gap sequence. Riemann--Roch gives $b_j(mx)=p^{\fr{m/p^j}-g}$ once $\fr{m/p^j}>2g-2$. Before this range the positions of the poles matter.
\subsection{A jump of sections in genus two}\label{sec:jump}
Take $p=3$ and let $X$ be the smooth projective model over $\Z_3$ of
\begin{equation}\label{eq:genustwo}
                         Y^2=T^5+1.
\end{equation}
The polynomial has squarefree reduction. At infinity the equation in $s=1/T$, $v=Y/T^3$ is $v^2=s+s^6$, giving a single smooth section $y$ there. The double cover has six branch points and genus two. Take the three further sections
\begin{equation}\label{eq:sections}
 x=(0,1),\qquad z=(3,\eta),\qquad w=(-1,0),
 \qquad \eta^2=244,\quad \eta\equiv-1\pmod3.
\end{equation}
Hensel's lemma gives $\eta$, and the four reductions are distinct. Compare $D=3(x+z)$ with $D'=3(x+w)$.

On either fibre a divisor of degree two has a two-dimensional space of sections precisely when it is canonical, and a one-dimensional space otherwise, by Riemann--Roch. The differentials $dT/Y,T\,dT/Y$ form a basis, as is seen from their orders at infinity and regularity at the branch points. Hence the effective canonical divisors are the fibres of $T$. In the generic fibre neither pair is canonical. In the special fibre $x+z$ is canonical and $x+w$ is not. In particular the section $1/T$ vanishing at $y$ for the first pair in characteristic three does not lift with that bound.

Both large divisors have five independent sections. Their two coordinate rings modulo three are therefore isomorphic to the same truncated polynomial algebra in four variables with the cube of each variable zero. The underlying curve, hence its unmarked Frobenius spectrum, is unchanged. The integral layers distinguish the two bounds (Table~\ref{tab:jump}).

\begin{table}[htbp]
\centering
\small
\caption{Genus-two layers and augmentation groups from \eqref{eq:count} and \eqref{eq:smith}.}\label{tab:jump}
\smallskip
\begin{tabular}{c@{\qquad}ccc@{\qquad}l}\toprule
 Bound & $b_0$ & $b_1$ & $b_2$ & $J$ \\ \midrule
 $D$  & $81$ & $3$ & $1$ & $(\Z/3)^{78}\oplus(\Z/9)^2$ \\
 $D'$ & $81$ & $1$ & $1$ & $(\Z/3)^{80}$ \\ \bottomrule
\end{tabular}
\end{table}

Here $b_j=1$ for $j\ge2$. The two copies of $\Z/9$ detect exactly the extra special-fibre section and the square of its parameter.

The same jump enters the joint algebra. Give three functions the common bound $D$ and impose $UV=W$. At $j=1$ write $U=1+a/T$ and $V=1+b/T$. The product fits the bound exactly when $ab=0$. Thus $C_1=\F_3[a,b]/(a^3,b^3,ab)$ has dimension five, against nine with unrestricted product. Since $b_2=1$, the joint augmentation ideal has exactly four elementary divisors equal to nine.

\subsection{A minimum for simultaneous equations}
Regard $M$ as a matrix over $k$. Suppose $V_M=\ker(M\bmod p)\ne0$ and the set $\Sigma=\{x_1,\ldots,x_d\}$ is nonempty. Let $\delta$ be the least support size of a nonzero vector in $V_M$. Let $\gamma$ be the least degree of the pole divisor of a nonconstant $k$-rational function on $C$ with poles in $\Sigma$. Both minima exist, the second by Riemann--Roch.
\begin{cor}\label{cor:min}
Among bounds for which $J$ has an element of order $p^{j+1}$, the minimum of $\sum_i\deg D_i$ is $p^j\gamma\delta$. Every minimizing tuple has a common pole divisor $p^j(f)_\infty$ on the support of a minimum-weight vector in $V_M$ and zero elsewhere, where $\deg(f)_\infty=\gamma$. All such tuples attain the minimum.
\end{cor}
\begin{proof}
By \eqref{eq:smith} the test is $b_j>1$. The algebra $C_j$ is a finite local $k$-algebra with residue field $k$ by \eqref{eq:trunc}. Nakayama's lemma makes the test equivalent to a nonzero tangent vector. Substitution of $1+\epsilon f_i$ for $u_i$, with $\epsilon^2=0$, gives exactly
\begin{equation}\label{eq:tangent}
       f_i\in H^0(C,\OO_C(D_i^{[j]}-y)),\qquad M(f_i)_i=0.
\end{equation}
Expand the $f_i$ in a common $k$-basis of their span. Each coefficient vector belongs to $V_M$. At least $\delta$ functions are nonzero, each costing at least $p^j\gamma$. At equality the subspace of $V_M$ supported on these $\delta$ positions has dimension one, since two independent vectors would allow cancellation of a coordinate. Thus $f_i=v_i f$. All inequalities must be equalities, which forces precisely the claimed divisors. Conversely choose such $v$ and $f$, subtract $f(y)$ from $f$, and use \eqref{eq:tangent}.
\end{proof}
For the oriented incidence matrix of a finite simple graph with a cycle, using nonnegative representatives modulo $p$, $\delta$ is its girth. The support of a nonzero flow has no vertex of degree one, and a cycle carries a unit flow with suitable signs. For a triangle of matrix compositions, scalar changes satisfy $u_{12}u_{23}=u_{13}$, independently of the three positive matrix sizes, by testing matrix units. On a complex one may fix the scalars on a spanning tree and impose these equations on all faces. This treats the scalar equations behind \cite[Section 1]{ATG}. Bounds are imposed in this chosen frame. No quotient by a lattice stabilizer or change of tree is made.
\begin{example}\label{ex:triangle}
On $\PP^1$ require $UV=W$ and give all three functions the bound $p^j\infty$, with base point zero. In the smaller problem $U=1+aT$, $V=1+bT$, and $W$ is determined. Its degree bound requires $ab=0$. Hence $C_j=k[a,b]/(a^p,b^p,ab)$, of dimension $2p-1$. Forgetting the bound on the product gives dimension $p^2$. The deficit $(p-1)^2$ counts exactly the mixed monomials lost at this layer.
\end{example}
\subsection{Bounding every character value}\label{sec:cycles}
There is a way to dispense with the choice of generators. Let $H$ be any finitely generated abelian group, $V_H=H/pH$ and $r_0=\dim_k V_H$. Introduce one function $u_v$ for each $v\in V_H$ and require $u_0=1$ and $u_{v+w}=u_vu_w$. This is a system of the form \eqref{eq:functor}, since $u_v^p=1$. It prescribes a $p$-torsion character of $H$ on the punctured curve with every value bounded. In the setting of \cite[(1.3)]{ATG} one can take $H=H_1(\Delta^r,\Z)$ of the reduced support. Only this abelian group is used as input.
\begin{cor}\label{cor:character}
Let $A$ on the marked sections reduce to a pole divisor of minimum positive degree $\gamma$ as in Corollary~\ref{cor:min}, and set $W_A=H^0(C,\OO_C(A-y))$. For the common bound $p^jA$ on all values, let $J_H$ be the augmentation ideal. There is a natural isomorphism of additive groups, equivariant for endomorphisms of $H$,
\begin{equation}\label{eq:character}
                   p^j J_H\simeq (H/pH)\otimes_k W_A^\vee .
\end{equation}
In particular $W_A$ is a line and there are exactly $r_0$ elementary divisors equal to $p^{j+1}$, with none larger.
\end{cor}
\begin{proof}
A nonzero $f\in W_A$ exists by subtracting its value at $y$ from a function with pole divisor $A$. Two independent functions would allow cancellation of a leading coefficient at a rational pole, contradicting minimality. Thus $W_A=kf$. In the smaller problem write $u_v=1+a_v f$. The functions $f,f^2$ are independent by their pole orders, so the relations become
\begin{equation}\label{eq:add}
                  a_{v+w}=a_v+a_w,\qquad a_v a_w=0
                  \quad (v,w\in V_H).
\end{equation}
These equations also imply $a_v^p=0$. Thus $C_j$ is the square-zero extension of $k$ by $V_H\otimes_k W_A^\vee$. Indeed $v\otimes f^\vee$ goes to $a_v$, which changes by the inverse scalar when $f$ is rescaled. The next bound $\fr{A/p}$ has degree less than $\gamma$, so $C_{j+1}=k$. Now \eqref{eq:algebra} gives \eqref{eq:character} since $p^{j+1}J_H=0$. All maps respect $u_v\mapsto u_{\alpha v}$ for an endomorphism $\alpha$ of $H$.
\end{proof}
Bounding just the values on a basis would give $b_j=p^{r_0}$ in place of $1+r_0$. For a concrete distinction between traces and integral images take the graph of two vertices joined by three edges oriented in the same direction. Let $H$ be its first integral homology and $p=3$. Then $V_H$ is the plane of coordinate sum zero in $k^3$. Cyclically permuting the edges induces $g$ with the same traces of all powers as the identity on this plane. But the fixed subspace is the line spanned by $(1,1,1)$. Consequently $(g-1)p^jJ_H$ has order three, whereas the corresponding image for the identity has order one.

\subsection{Two-sided bounds and exterior powers}\label{sec:two}
On the projective line with base point zero and pole at infinity take two polynomials $P=1+\sum_{i=1}^m c_i T^i$ and $Q=1+\sum_{i=1}^n d_i T^i$. Impose $PQ=1$ and $P^p=1$, which imply $Q^p=1$. Write $B_{m,n}$ for the resulting ring over $R$ and give each coefficient its index as weight. Put $A_{m,n}=R[c,d]/(PQ-1)$, where an identity in $T$ always imposes every coefficient.
\begin{cor}\label{cor:whole}
For $q=p^j$ the map defined by $P(T)\mapsto P_{\rm small}(T^q)$ and likewise for $Q$ identifies
\begin{equation}\label{eq:whole}
 B_{m,n}/B_{m,n}[p^j]\ \simeq\ B_{\fr{m/q},\fr{n/q}}.
\end{equation}
Weights on the right are multiplied by $q$. For $m,n>0$ the exponent of the augmentation ideal is $p^{1+\fr{\log_p\min(m,n)}}$.
\end{cor}
\begin{proof}
The kernel of the substitution is generated by coefficients with index not divisible by $q$, as is seen by setting these coefficients to zero in the presentation. By \eqref{eq:derivative} the kernel lies in $B_{m,n}[p^j]$. The two quotients of $B_{m,n}$ have the same dimensions in every $p$-adic layer by \eqref{eq:algebra}, since successive floors compose and dividing a finitely generated $R$-module by its $p^j$-torsion shifts its layer dimensions by $j$. The induced surjection from the small ring to the left side is an isomorphism by the elementary divisor theorem. The smaller special fibre has a nonzero tangent exactly when both smaller bounds are positive, by $P=1+\epsilon T$, $Q=1-\epsilon T$. This gives the exponent.
\end{proof}
\subsubsection{The exterior-power calculation}
Set $M_0=\fr{m/q}$, $N_0=\fr{n/q}$, $L=M_0+N_0$ and suppose $M_0,N_0>0$. Let $S$ raise the exponent in $k[X]/X^L$. As a vector space the layer in \eqref{eq:algebra} is the quotient of $\bigwedge^{M_0}k^L$ by the sum of the images of all positive coefficients of
\begin{equation}\label{eq:wedge}
                     \bigwedge\nolimits^{M_0}(1+zS^p).
\end{equation}
In the smaller problem write $P=\prod_{i=1}^{M_0}(1+x_iT)$ with formal roots. In $A_{M_0,N_0}\otimes_R k$, eliminating $Q$ sets the complete symmetric functions of degrees $N_0+1,\ldots,L$ to zero. This gives the rectangular Schur basis \cite[Theorem 2.7]{Gr}. Multiplication by the Vandermonde determinant, followed by reduction modulo every $x_i^L$, sends a basis element to the alternating determinant with exponent set $\{\lambda_{M_0+1-i}+i-1\}_i$. These determinants are the images of the wedge basis under alternation. They have disjoint supports and coefficients $\pm1$. Partitions outside the rectangle give zero. Multiplication by $\prod(1+zx_i^p)$ raises the exponents as in \eqref{eq:wedge}, and its positive coefficients are the $c_i^p$. This uses no division by a factorial.
More precisely, put $T_0=(S^p)^\vee$ on the dual of $k^L$. The exterior-power description is the specialization $f=X^L$, $a=M_0$, $b(X)=1+zX^p$ of \cite[Lemma 2.2]{Shuffle}. Under the exterior pairing the images in \eqref{eq:wedge} are the degree-one shuffle relations for $T_0$ in \cite[(1.1)]{Shuffle}. The Pl\"ucker quadrics contribute no linear terms. The nonempty residue classes of exponents modulo $p$ give $\min(p,L)$ chains, with lengths differing by at most one. Thus the degree-one count for every such pair $M_0,N_0$ is covered by \cite[Theorem 1.1(3), (7.4)]{Shuffle}. The mixed-characteristic comparison supplies the rescaled bounds and the quotient multiplication. Two simple counts illustrate the distinction.
\begin{enumerate}
\item The layer has full dimension $\binom{L}{M_0}$ precisely for $L\le p$. Otherwise the linear coefficient moves a wedge containing exponent zero but missing exponent $p$, and the term obtained by moving zero cannot cancel. At $L=p+1$ this is the only possible move. Its image has dimension $\binom{L-2}{M_0-1}$.
\item If $N_0\ge(p-1)M_0$, then $Q=P^{p-1}$ fits its bound. The dimension is $p^{M_0}$ by \eqref{eq:trunc}. At $L=pM_0$ this gives the rectangle in \cite[Theorem 3.1]{Shuffle} with $d=p$, $m=M_0$ and homogeneous degree one.
\end{enumerate}
For $p=2$ the inverse equals the original function. With $t=\min(m,n)$ this gives $b_j=2^{\fr{t/2^j}}$. Replacing the order $p$ in the defining equation by $p^2$ invalidates \eqref{eq:algebra} with the same scaling. For $p=2$, $m=n=1$ the order-four ring is $R[a]/(a^2,4a)$. Its layer at $j=1$ has dimension two and the zero-bound problem has dimension one.
The scalar hypothesis is also essential. Over $k$, on the line with $y=0$, the $2\times2$ matrices $I+cTE_{12}$ give an affine line of solutions to $U^p=I$ with at most a simple pole at infinity. At $p=2$, $I+TE_{12}$ and $I+TE_{21}$ both square to $I$, but their product has trace $T^2$ and cannot square to $I$. Thus neither the finiteness nor the word argument extends to unrestricted matrices.

\section{Motion of the divisor}\label{sec:meet}
\subsection{Variation at the last digit}\label{sec:lastdigit}
Fix $X,y,M$ and $j\ge1$. Suppose $\DD'$ and $\DD$ agree as Cartier divisors label by label on $X_j$. The source of $\partial_j$, its target and $e_j$ are then common to the two problems. Choose local equations on $X_{j+1}$ differing by $d'_i=d_i+p^j r_i$, after adjusting by a unit. Put
\begin{equation}\label{eq:normalvariation}
 \kappa_i=\bar r_i/\bar d_i\bmod\OO_C
      \in H^0(\bar D_i,\OO_C(\bar D_i)|_{\bar D_i}),\qquad
 A_i=Q(\TT+\ff_i)^{p^j}.
\end{equation}
The quotient defining $\kappa_i$ is local. Changes of generators agree up to a common unit modulo $p^j$ because $d_i$ is regular there. The ratios therefore change by regular functions and give the displayed global section. We use the sign corresponding to the change of the equation.
\begin{theorem}[Last-digit variation]\label{thm:variation}
For $Q\in(C_j^0)^\vee$ we have
\begin{equation}\label{eq:variation}
 \partial'_j(Q)-\partial_j(Q)=
 \left[p^{j-1}\bigl(\pol_{\bar D_i}(\kappa_i A_i)\bigr)_i\right].
\end{equation}
Here $p^{j-1}$ denotes injection of principal parts at precision one into precision $j$, followed by passage to the quotient in \eqref{eq:obstruction}.
\end{theorem}
\begin{proof}
Use the same lifts of $Q$ and the functions for both divisors. Let $a$ be a coefficient of the translated $\widetilde Q^{p^j}$ and lift the regular function $\bar d_i\bar a$ to a local regular function $b$. Representatives for the two principal parts that vanish modulo $p$ are $a-b/d'_i$ and $a-b/d_i$. Subtract after division by $p$ in the punctured chart. The difference is
\begin{equation}\label{eq:reciprocal}
    \frac{b}{p}\left(\frac{1}{d_i}-\frac{1}{d'_i}\right)
                   =p^{j-1}\frac{br_i}{d_i d'_i}\quad\bmod p^j .
\end{equation}
Division on the left applies to the whole numerator. The last expression depends only on the reduction of the fraction, which is $\bar a\bar r_i/\bar d_i$. Since $\bar a$ is bounded by $\bar D_i$, adding a regular function to the representative of $\kappa_i$ does not affect the principal part. The injected polynomial belongs to $\mathcal E_j$ since it is killed by $p$. This proves \eqref{eq:variation}.
\end{proof}
Thus for fixed precision-$j$ data the obstruction is an affine-linear function of the last digit. The source and the spaces of the $\kappa_i$ are finite dimensional. Their joint images together with the image of $\partial_j$ span a finite-dimensional target. In bases the conditions $b_j\ge b$ are the rank conditions $\operatorname{rank}\partial'_j\le\dim C_j^0-b$ on an affine-linear matrix.

\subsection{A simple pole approaching a fixed pole}
Return to the general curve. For a single function without additional relations one can sometimes avoid the last digit altogether. In the next two statements the only word used is $u^p$.
\begin{lemma}\label{lem:congruence}
Let $D,D'$ be effective horizontal divisors away from $y$, equal as Cartier divisors over $R/p^j$ for $j\ge1$. Suppose $H^1(C,\OO_C(\bar D))=0$, where the bar denotes restriction to $C$. Then $B_D/p^{j+1}B_D$ and $B_{D'}/p^{j+1}B_{D'}$ are isomorphic by an isomorphism inducing the given identification modulo $p$.
\end{lemma}
\begin{proof}
As in Section~\ref{sec:integral}, vanishing gives finite free spaces of sections with arbitrary base change, also for $pD,pD'$ by the inclusions of effective divisors. Choose bases in the kernels of evaluation at $y$ lifting the same basis over $R/p^j$. In the resulting common coordinates the two normalized universal Taylor series are congruent modulo $p^j$. Their $p$th powers are congruent modulo $p^{j+1}$ by the binomial theorem. The Taylor coefficients impose the full equations by the split jet argument, proving the assertion.
\end{proof}
Take disjoint rational sections $x_\nu,y$ and now allow a set $I$ of indices with one additional section $z_\nu$ for each $\nu\in I$, distinct from $x_\nu$ and reducing to it. Write
\begin{equation}\label{eq:near}
  D=\sum_\nu d_\nu x_\nu+\sum_{\nu\in I}z_\nu,\qquad
  a_\nu=\max\{b\ge1:z_\nu\bmod p^b=x_\nu\bmod p^b\}\quad(\nu\in I).
\end{equation}
Set $\epsilon_{\nu j}=1$ if $\nu\in I$ and $j\le a_\nu$, and zero otherwise. In particular $\epsilon_{\nu 0}$ records every additional section.
\begin{theorem}\label{thm:near}
Assume $H^1(C,\OO_C(\bar D))=0$. Then \eqref{eq:count} holds for \eqref{eq:near} with
\begin{equation}\label{eq:precision}
                D_j=\sum_\nu\left\lfloor\frac{d_\nu+\epsilon_{\nu j}}{p^j}\right\rfloor\,\bar x_\nu .
\end{equation}
Source Frobenius also gives the canonical isomorphism \eqref{eq:algebra} for this single function with the displayed bound.
\end{theorem}
\begin{proof}
The case $j=0$ follows directly from \eqref{eq:trunc}. For $j\ge1$ first replace all $z_\nu$ with $a_\nu\ge j$ by $x_\nu$. Lemma~\ref{lem:congruence} preserves the layer. Call the new divisor $D^*$ and let $A$ be the divisor obtained by deleting the remaining additional sections. Then $\fr{\bar A/p^j}=D_j$, with the floor taken coefficientwise. The inclusion of the solutions for $A$ into those for $D^*$ gives a surjection on coordinate rings. Indeed $Z=D^*-A$ is finite flat over $R$. The exact sequence with quotient $\OO(D^*)|_Z$ stays exact under base change, and setting the restriction to $Z$ equal to zero gives a closed immersion. Theorem~\ref{thm:count} for $A$ gives the required lower bound.

The finiteness proof of Lemma~\ref{lem:finite} applies unchanged to $D^*$ using the free space of sections in Lemma~\ref{lem:congruence}. For the upper bound Lemma~\ref{lem:upper} still forces descent with the bound $\fr{\bar D^*/q}$, where $q=p^j$. It uses only the Taylor series at $y$ and the special fibre. It remains to remove the last possible pole at a pair with $a_\nu<j$ and $q\mid d_\nu+1$. In the completed local ring $R[[t]]$ at the closed point choose a parameter $t$ along $x_\nu$ so that $z_\nu$ is at $t=c$, with $v_p(c)=a_\nu$. Locally write the universal section as $u=F(t)/(t^d(t-c))$, with $d=d_\nu$. The identity $p\,du=0$ off the poles gives
\begin{equation}\label{eq:deriv-near}
        p\bigl(t(t-c)F'(t)-((d+1)t-dc)F(t)\bigr)=0 .
\end{equation}
Here one clears denominators on the curve before completion, using that the sections are relative Cartier divisors. The constant coefficient is $pdcF(0)=0$. As $p\nmid d$, this kills $F(0)$ by $p^{a_\nu+1}$, hence by $p^j$. Thus the leading polar coefficient at this point vanishes in $S_j(D^*)$. The descended bound drops by one exactly where needed. The small ring for $D_j$ thus surjects onto this quotient, giving the upper bound.
The surjection is therefore an isomorphism. Its target is defined inside the special fibre by the kernel of multiplication by $p^j$ modulo $p^{j+1}$. Lemma~\ref{lem:congruence} identifies these kernels for $D,D^*$, proving canonicity.
\end{proof}
On $\PP^1$ with $y=\infty$ use $[c]$ for the section at $T=c$. Take $p=2$ and $D=3[0]+[2]$. The dimensions start with $16,4,1$ and stay at one. Keeping the points separate throughout would give $b_1=2$, and treating them as a single pole throughout would give $b_2=2$. More generally a moving simple pole in $(m-1)[0]+[c]$ can first be distinguished from the merged divisor at $j=v_p(c)+1$ when $p^j\mid m$.
\subsection{Cancellation at a multiple collision}\label{sec:failure}
At $p=2$ on $\PP^1$, with affine coordinate $t$ and $y=\infty$, take $D=2[0]+[2]+[-2]$. Its equation $t^4-4t^2$ is $t^4$ modulo four. At precision eight use a basis element $t^{-1}$ with variable $T$ and take $P=T^4$. In its translate the constant coefficient $t^{-4}$ alone fails the bound. Correct the polynomial to
\begin{equation}\label{eq:cancel}
                 P=T^4+4U^2,\qquad f_U=t^{-3}.
\end{equation}
Now the constant coefficient is $t^{-4}+4t^{-6}$, the reciprocal of the true equation modulo eight. The other coefficients satisfy the bound and $2\,dP=0$. Thus $b_2=2$ by the matching upper bound. Grouping points modulo four gives two pairs and would give one.
The congruence lemma gives the same answer. The moving equation retains a cancellation invisible in the partition into pairs.
\subsection{Why the cohomology hypothesis matters}
The vanishing in Lemma~\ref{lem:congruence} and Theorem~\ref{thm:near} cannot be omitted. Over $\Z_2$ take the double cover
\begin{equation}\label{eq:special}
  Y^2+Y=T^7,\qquad s=1/T,\qquad v=Y/T^4,\qquad v^2+s^4v=s .
\end{equation}
The partial derivatives in $Y$ on the finite chart and in $s$ at infinity give smoothness on the special fibre, hence everywhere by properness and flatness. The direct image of the structure sheaf on the line is $\OO\oplus\OO(-4)$, by the displayed change of basis. Hence the fibres are geometrically connected of genus three. Write $x$ for infinity and $y=(0,0)$. The poles of $T,Y$ at $x$ have orders two and seven. On the special fibre the sections with bound $4x$ or $5x$ have basis $1,T,T^2$, by the distinct pole orders of $T^i,T^iY$. Thus $h^1(4x)=1$ and $h^1(5x)=0$.

Take the section $z$ with $v=2$ and $s$ the Hensel root of $s=4+2s^4$ reducing to zero. Put $D=3x+z$. For representability and finiteness use a large $E\ge D$ as before, with the finite flat restriction to $E-D$ in place of separate principal parts. In the completed chart at infinity write the universal function as $F(v)/(v^3(v-2))$. Over $B_D/4B_D$ one has
\begin{equation}\label{eq:cartier}
                 v^5=v^3(v-2)(v+2).
\end{equation}
Thus $D\le5x$ modulo four, and the coefficient at order $-5$ is $2F(0)$. Every section with bound $5x$ is a combination of $1,T,T^2$ by base change, so this coefficient is zero. It follows that $F(0)\in 2B_D+B_D[2]$. The quotient for $j=1$ therefore loses the pole of order four. Lemma~\ref{lem:upper} now gives descent to the bound $x$, which allows only constants. Hence $b_1(D)=1$ although $b_1(4x)=2$. The divisors agree modulo two and their coordinate rings differ already modulo four.

In the language of \eqref{eq:variation}, $\partial_1$ changes from zero at $4x$ to a map of rank one at $3x+z$. A first moment reducing to $T^2$ would have to lift that function to the new bound. Its coefficient at $v^{-5}$ exhibits precisely the obstruction.

\section{A three-dimensional layer for one function}\label{sec:three}
\begin{theorem}\label{thm:three}
There is a single effective horizontal Cartier divisor over $\Z_2$ for which the full second floor algebra is $k[a,b]/(a^2,b^2)$ and the comparison gives
\begin{equation}\label{eq:three}
                   S_2=k[a,b]/(a,b)^2,\qquad b_2=3.
\end{equation}
Thus the obstruction can be nonzero while it removes no tangent direction.
\end{theorem}
\begin{proof}
Use the smooth projective model over $\Z_2$ of
\begin{equation}\label{eq:curve}
          w^3=t^{16}+t+1,\qquad x=\infty,\qquad y=(0,1).
\end{equation}

For the chart at infinity set $s=1/t$, $\tau=t^5/w$ and $c(s)=1+s^{15}+s^{16}$. The equation is $\tau^3c(s)=s$ where $c(s)$ is invertible. The two charts give a finite flat triple cover of the line. The polynomial on the right of \eqref{eq:curve} is squarefree modulo two, and the derivative in $s$ is a unit at infinity. Smoothness follows by properness. The discriminant of $t^{16}+t+1$ is a unit, so both geometric fibres have simple zeros. These rule out a cube in the rational function field and prove geometric integrality. At $x$ the parameter $\tau$ gives pole orders three and sixteen for $t,w$. On $C$ the affine ring has basis $1,w,w^2$ over $k[t]$, so the distinct orders $3a+16b$ for $a\ge0$, $0\le b\le2$, exhaust the pole orders. In particular $26$ is a gap.
Take $\phi$ in the completed local ring at $x$. We compute identities involving poles in the Laurent ring $R((\tau))$ or its indicated reduction, and test regularity in the corresponding power series ring.
\begin{equation}\label{eq:phi}
    \phi=t^{-8}-2w^2t^{-16}+4w^4t^{-24},\qquad
    \phi(t^8+2w^2)\equiv1\pmod8 .
\end{equation}
The three terms have orders $24,16,8$ in $\tau$ and the reduction has order $24$. Weierstrass preparation gives a distinguished polynomial of degree $24$ up to a unit. Its quotient is finite free and local over $\Z_2$, generated by $\tau$. The ring map from the coordinate ring of the infinity chart to this quotient is surjective since $\tau$ belongs to the chart. The closed immersion extends to a closed immersion into $X$ because its image is closed by properness of the finite source. Invertibility of the ideal at the closed point follows by faithful flatness of completion and holds on the entire finite local subscheme. This defines an effective horizontal Cartier divisor $D$ disjoint from $y$ with $\bar D=24x$.

The normalized variations for $6x$ have basis $t,t^2$. Thus in $S_2$ the universal function has the form $1+a t^4+b t^8$, with $a^2=b^2=0$. Suppress the single label in $\ff,\hh$. Use variables $A,B_0,C_0$ corresponding respectively to the functions $t,w-1,wt^4$ on the punctured curve. These can be included in the adapted $k[F]$-basis, since their distinct pole orders $3,16,28$ cannot be twice a nongap. Use these functions as lifts. Modulo eight the following polynomials satisfy \eqref{eq:translate}.
\begin{equation}\label{eq:cert}
           P_1=A^4-4C_0,\qquad P_2=A^8+2B_0^2+4B_0 .
\end{equation}
Indeed $2\,dP_i=0$. Their translated constant coefficients are $t^4-4wt^4$ and $t^8+2w^2-2$. For the first constant we have
\begin{equation}\label{eq:regular}
  \phi(t^4-4wt^4)\equiv
    t^{-4}-2w^2t^{-12}+4w(t^{-19}+t^{-20})\pmod8 .
\end{equation}
The second constant satisfies the bound by \eqref{eq:phi}. To check all coefficients explicitly, discard the translated constant and the terms with scalar coefficients. The remaining terms of the two polynomials modulo eight are respectively
\begin{equation}\label{eq:mixed}
 \begin{aligned}
 &4A^3t+6A^2t^2+4At^3,\\
 &4A^6t^2+6A^4t^4+4A^2t^6+4B_0 w .
 \end{aligned}
\end{equation}
Among the remaining coefficients those divisible by four need only the special bound $24x$, and the terms requiring precision four use $t^2,t^4$, both bounded modulo four by direct multiplication by $\phi$. Pure constant scalars are allowed. Thus $1,A,A^2$ belong to $K_2$ by taking fourth roots of the reductions. In particular $b_2\ge3$.

For the reverse bound, $t^6$ has no lift with bound $D$ modulo four. Indeed a lift on the affine open must be $t^6+2L$ with $L$ regular there modulo two, and
\begin{equation}\label{eq:gap}
             (t^6+2L)\phi\equiv t^{-2}+2t^{-8}(L-w^2/t^2)\pmod4 .
\end{equation}
This requires $L-w^2/t^2$ to have pole order at most $24$. Then $L$ must have pole order $26$, a gap. On the other hand $t^2,t^4,t^8$ all lift modulo four, the last by \eqref{eq:phi}. The variations at the first smaller bound $12x$ have basis $t,t^2,t^3,t^4$. Consequently every reduced first moment from precision four has zero coefficient at $t^6$ by Lemma~\ref{lem:unbounded} and the preceding lifting test. Here $t$ is also a parameter at $y$. Write the original universal expansion in $B$ as $1+\sum_{m>0}z_mt^m$. Since the reduced functionals form the full dual of $S_1$, they force $z_6$ to vanish in $S_1$. Equivalently, in $B$ we have
\begin{equation}\label{eq:lost}
                    z_6=2c+e,\qquad 2e=0.
\end{equation}
Choose $v$ with $2v=z_6^2$, possible by the special-fibre power relations. Then $2(v-2c^2)=e^2$, so $4(v-2c^2)=0$ and $v$ vanishes in $S_2$. The coefficient of $t^{12}$ in $u^2=1$ gives in $B$
\begin{equation}\label{eq:missing}
              2\left(z_{12}+v+\sum_{m=1}^5 z_m z_{12-m}\right)=0 .
\end{equation}
The parenthesis vanishes in $S_2$, where its only remaining term is $ab$. Together with the three independent polynomials this proves \eqref{eq:three}.
\end{proof}
The loss is one dimension in the square of the augmentation ideal. In particular replacing the pole space by any linear subspace and taking its truncated symmetric algebra cannot describe all moving divisors. The translation test detects the relation $ab=0$.

\subsection{All lifts of the divisor modulo four}
Keep the coordinates of \eqref{eq:curve} and \eqref{eq:phi}. For $h\in\Z_2[[\tau]]$ put
\begin{equation}\label{eq:deformedequation}
     \phi_h=\phi+4h,\qquad \mathcal I_{D_h}\widehat{\OO}_{X,x}=(\phi_h),
     \qquad h_m=[\tau^m]\bar h .
\end{equation}
\begin{theorem}[The deformation family]\label{thm:family}
Every lift to $X_3$ of the divisor $D|_{X_2}$ is represented by some $D_h$. In the coordinates of the common algebra $C_2^0=k[a,b]/(a^2,b^2)$ we have
\begin{equation}\label{eq:family}
       S_2(D_h)=k[a,b]\big/\bigl((a,b)^2,\ h_7a+h_{19}b\bigr).
\end{equation}
Its dimension is three when $h_7=h_{19}=0$ and two otherwise.
\end{theorem}
\begin{proof}
Every $\phi_h$ reduces to order $24$ and gives a horizontal divisor by the same preparation and closed immersion argument as in Theorem~\ref{thm:three}. Conversely, in the completed chart a generator of any lift agrees with $\phi$ modulo four up to a unit. Lift the unit and normalize to obtain $\phi+4h$ modulo eight. Equality of the ideals descends by faithful flatness of completion at $x$, the only point of their support on $X_3$. The ratio of two normalized generators of the same ideal is $1+4v$ modulo eight because $\phi$ is a nonzerodivisor modulo four. Hence $\bar h$ changes only by $t^{-8}\bar v$, of order at least $24$. This proves that the two displayed coefficients are well defined for the given parameter.

The argument from \eqref{eq:lost} to \eqref{eq:missing} uses only the modulo-four lifting test and the common upper bound at $j=2$. Hence $ab=0$ for every $h$. In $(C_2^0)^\vee$, the additive polynomials $A,A^2$ are dual to $a,b$. Indeed their one-point moments are $t,t^2$ and additivity kills the square of the augmentation ideal. The constant polynomial is always admitted. It remains to decide which $Q=\alpha A+\beta A^2$ belong to $K_2$.

Lift $\alpha,\beta$ to zero or one and put $P_*=\alpha P_1+\beta P_2$. By \eqref{eq:ghost} every polynomial of $\HH_3$ reducing to $Q^4$ has the form
\begin{equation}\label{eq:corrections}
              P=P_*+2\widetilde G^2+4\widetilde L,\qquad G,L\in k[\TT].
\end{equation}
Suppose $P$ is admissible for $D_h$. Modulo four the bounds agree and $P_*$ is admissible there. It follows that $G(\TT+\ff)^2$ has bound $24x$. Thus $g=G(\ff)$ has bound $12x$ and is of the form $\sum_{m=0}^4 c_m t^m$. In computing $2\widetilde G(\hh)^2$ we may use any lift $\tilde g$ of this sum by the binomial congruence.

Multiply the constant term of the translate by $\phi_h$. Subtract the regular terms $\phi P_*(\hh)$ and $2t^{-8}\tilde g^2$, using the termwise lift of $g$. The remainder is divisible by four. Divide by four, reduce modulo two and multiply by $t^8$. Regularity of the original expression is equivalent to
\begin{equation}\label{eq:Laurentcondition}
   \bar h(\alpha t^{12}+\beta t^{16})-w^2 t^{-8}g^2+L(\ff)
                        \ \in\ \tau^{-24}k[[\tau]] .
\end{equation}
The first two terms have pole order at most $48$. So must $L(\ff)$, since no larger pole could cancel. The equation at infinity gives
\begin{equation}\label{eq:infinityexpansion}
 t=\tau^{-3}(1+O(\tau^{45})),\qquad w=\tau^{-16}(1+O(\tau^{45})).
\end{equation}
Consequently, in pole orders from $25$ to $48$, each affine basis element of pole order at most $48$ contributes only its leading term, if any. Of these orders only $26$ and $29$ are missing from $3i+16b'$ for $i\ge0$, $0\le b'\le2$. The possible orders from $w^2t^{-8}g^2$ are $8+6m$. Thus the coefficients at orders $29$ and $26$, respectively, are
\begin{equation}\label{eq:twogaps}
         \alpha h_7+\beta h_{19},\qquad
         \alpha h_{10}+\beta h_{22}-c_3 .
\end{equation}
The first must vanish. Conversely assume it vanishes. Put $c_3=\alpha h_{10}+\beta h_{22}$ and $g=c_3t^3$. Use $G=c_3T_{t^3}$, choosing $t^3$ as a further basis element, possible since its pole order nine is odd. The second coefficient now vanishes as well. Cancel every remaining term of pole order above $24$ in \eqref{eq:Laurentcondition} by an affine basis element. Subtracting the value of the resulting correction at $y$ leaves the bound unchanged. Express that normalized function in the basis $F^a f_\beta$ to obtain an additive polynomial $L$ giving the correction.

Finally the nonconstant coefficients of the translate of $P_*$ reduce to scalars, so the change by $4h$ preserves their regularity after clearing the denominator. In the new terms of \eqref{eq:corrections} the only additional nonscalar coefficient of a nonconstant monomial is $4c_3t^3$, which satisfies the bound. Thus every coefficient passes the translation test. The surviving forms satisfy exactly $\alpha h_7+\beta h_{19}=0$. Taking their annihilator proves \eqref{eq:family}.
\end{proof}
In this family the two gaps have different effects. The coefficient at order $26$ can be changed by the preceding Witt coordinate. The coefficient at order $29$ survives every such change. This is the quotient by simultaneous corrections in \eqref{eq:obstruction} in local coordinates.

\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\end{document}